\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Detecting positive entropy on minimal attractors of binary-action games},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\sig}{\Sigma^0_1}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\eps}{\varepsilon}
\title{Detecting positive entropy on\\ minimal attractors of binary-action games}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
Can one decide from a rational payoff table whether the unique minimal attractor of the replicator flow has positive topological entropy? We construct a family of two-action games with a fixed number of players, a common weak preference graph and a single sink. The entropy of the full flow is the same positive constant throughout the family. Positivity of the entropy on the minimal attractor is~$\sig$-complete as a property of the integer parameter.

The proof encodes nonnegative integer solutions of polynomial equations by correlations along a single orbit. An intermediate flow has zero topological entropy. Its minimal attractor contains a nonstationary periodic orbit outside the content of the sink exactly when a solution exists. A fixed positive-entropy flow runs at a speed that vanishes on the content. The ratio of attractor entropy to full entropy equals the largest invariant average of this speed on the intermediate attractor. This ratio is uniformly upper semicomputable. No total computable positive function of the input bounds its positive values from below.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}

A replicator flow can have positive topological entropy on an invariant face that its minimal attractor never meets. Even knowing the entropy of the full flow and knowing that the minimal attractor is unique, can we decide whether any entropy remains on that attractor? We give a family in which the answer depends on whether a polynomial has a zero in nonnegative integers.

The distinction between a sink of the preference graph and an attracting set of mixed profiles already arises in four-by-four games. At a heteroclinic threshold, attraction changes while all pure comparisons stay strict and fixed~\cite[Theorem~1.1]{YuanSunThreshold}. Weighted payoff inequalities give quantitative certificates of attraction in bimatrix games~\cite[Theorem~3.2]{YuanSunCertificates}. More generally, the minimal attractors are precisely the isolated sink chain components~\cite[Theorem~2.3 and Corollary~2.4]{YuanSunMergers}. A local source test decides attraction of the content of a sink in two-row games and strict three-by-three games~\cite[Theorems~2.1 and~4.1]{YuanSunSmall}. When both double-difference matrices have rank at most one, failure of attraction has a four-cell witness~\cite[Theorem~1.1]{YuanSunLowRank}. For arbitrary rational games, even the existence of a minimal attractor is~$\Sigma^0_3$-complete~\cite[Theorem~1.3]{YuanSunArithmetic}. Here existence and uniqueness hold for every input. The decision problem concerns the dynamics within that set.

Biggar and Shames~\cite[Theorem~5.2]{BS} locate the content of a sink in a single chain component. Biggar and Papadimitriou~\cite{BP} show how local sources can obstruct a one-to-one correspondence between sinks and attractors. Our games have no local source. On the computational side, Andrade, Frongillo and Piliouras~\cite{AFP} study reachability along a prescribed replicator trajectory, and Hirota~\cite{Hirota} studies the probability of convergence to a designated strict pure equilibrium. For entropy, a single trajectory can help establish a lower bound, but a zero upper bound must account for all invariant measures on the attractor.

\subsection{Games and attractors}

Let~$A_i$ be the finite action set of player~$i$, let~$A=\prod_i A_i$ and put~$X=\prod_i\Delta(A_i)$, where~$\Delta(A_i)$ is the probability simplex. Extend payoffs~$u_i$ by independent mixing. The replicator flow~$\varphi_t$ solves
\begin{equation*}
 \dot x_{i\alpha}=x_{i\alpha}g_{i\alpha}(x)\,,\qquad
 g_{i\alpha}(x)=u_i(\alpha,x_{-i})-u_i(x)\,.
\end{equation*}
Every product face and its relative interior are invariant in both time directions. We use the relative topology of~$X$. For a two-action player we usually record only the probability~$x_i$ of action~$1$. If its payoff minus that of action~$0$ is~$\Delta_i$, then~$\dot x_i=x_i(1-x_i)\Delta_i$.

The \emph{preference graph} has vertex set~$A$ and an arc for each unilateral switch that weakly increases the switching player's payoff. Ties give both arcs. A \emph{sink} is a strongly connected component with no outgoing arc. For a sink~$H$ write
\begin{equation*}
 K=\cont(H)=\Big\{x:\prod_i\supp x_i\subseteq H\Big\}\,,\qquad
 Z(x)=\sum_{\alpha\notin H}\prod_i x_{i,\alpha_i}\,.
\end{equation*}
The \emph{content}~$K=Z^{-1}(0)$ is the union of the product faces all of whose vertices belong to~$H$.

\begin{definition}
A nonempty compact invariant set~$D$ is \emph{attracting} if it has a neighborhood~$U$ such that
\begin{equation*}
 \lim_{t\to\infty}\sup_{x\in U}\dist(\varphi_t x,D)=0\,.
\end{equation*}
A \emph{minimal attractor} is an attracting set with no proper attracting subset. We allow~$D=X$.
\end{definition}

\begin{definition}
A \emph{local source} for~$H$ is a point of~$K$ that is a quasi-strict Nash equilibrium of the game with all payoffs negated on some subgame face~$J\not\subseteq K$ containing the point. In the original game, each player's actions in use have equal payoff and every unused action available in~$J$ pays strictly more.
\end{definition}

\subsection{Main results}

Write~$h(\psi,D)=h_{\mathrm{top}}(\psi_1|_D)$ for the entropy of a flow on a compact invariant set, with natural logarithms. We take~$\N=\{0,1,\ldots\}$. A subset of~$\N$ is~$\sig$-complete if it is computably enumerable and the halting problem has a computable many-one reduction to it.

\begin{theorem}\label{ent:main}
There are a fixed number~$r$ of players and a computable family~$(G_b)_{b\in\N}$ of games with two actions per player. Each pure payoff is a rational function of~$b$ over~$\mathbb Q$ defined at every nonnegative integer. The preference graph is fixed, with a unique sink~$H_*$ and no local source. The replicator flow~$\Phi^b$ has a unique minimal attractor~$\D_b$ and
\begin{equation*}
 0<h(\Phi^b,[0,1]^r)=h_*<\infty
\end{equation*}
with~$h_*$ independent of~$b$. The following properties define the same~$\sig$-complete set of parameters.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
 \item $h(\Phi^b,\D_b)>0$.
 \item $\D_b\setminus\cont(H_*)$ contains a nonstationary periodic orbit.
 \item $\D_b\setminus\cont(H_*)$ contains two distinct nonstationary periodic orbits and a heteroclinic orbit connecting them.
\end{enumerate}
Consequently no algorithm deciding any of these properties from an explicit rational payoff table halts on every table satisfying the stated promises.
\end{theorem}

\begin{theorem}\label{ent:gap}
Let~$R_b=h(\Phi^b,\D_b)/h_*$. There are uniformly computable rationals~$U_{b,n}\downarrow R_b$. For every total computable function~$f:\N\to\mathbb Q_{>0}$ there are infinitely many~$b$ with
\begin{equation*}
 0<R_b<f(b)\,.
\end{equation*}
Clearing denominators separately in each game preserves all three decision results and the assertion about the entropy ratio. The full entropy may then vary with~$b$.
\end{theorem}

The proof separates the two sources of difficulty. Section~\ref{ent:change} computes the entropy of a flow whose speed depends on a zero-entropy system. Section~\ref{und:sec} encodes an equation in correlations along one orbit. Sections~\ref{und:geom} and~\ref{ent:zerosec} use these correlations to determine when a minimal attractor extends beyond the content of its sink, while keeping the entire flow at zero entropy. Section~\ref{ent:positiveSec} supplies a fixed positive-entropy game. Section~\ref{ent:assembly} combines the games and proves both theorems.

\subsection{Which faces must an attracting set contain?}

If~$D$ attracts and~$\alpha(q)\cap D\ne\varnothing$, then~$q\in D$. Indeed, some sequence~$\varphi_{-t_k}q$ with~$t_k\to\infty$ enters the attracting neighborhood. Uniform attraction applied for times~$t_k$ gives~$\dist(q,D)=0$.

\begin{lemma}\label{pre:face}
Every attracting set contains the content of some sink. If it contains a vertex of~$H$, it contains all of~$\cont(H)$.
\end{lemma}
\begin{proof}
On the relative interior of a product face, choose a reference action~$\beta_i$ for each player. The log ratios~$z_{i\alpha}=\log(x_{i\alpha}/x_{i\beta_i})$ for the other available actions identify this interior with Euclidean space. Since
\begin{equation*}
 \dot z_{i\alpha}=u_i(\alpha,x_{-i})-u_i(\beta_i,x_{-i})
\end{equation*}
is independent of the player's own coordinates, the divergence vanishes. In either direction of time, no time map can send a compact neighborhood~$B$ in this space into its interior if the dimension is positive. Indeed, its compact image would miss a nonempty open part of~$\Int B$, since~$\Int B$ is nonempty, bounded and not closed. This contradicts preservation of finite volume on~$B$.

If~$D$ attracts, its intersection with any face~$J$ meeting it attracts in~$J$. By compactness, points of~$J$ approaching~$D$ must approach~$D\cap J$. Choose a face of least dimension meeting~$D$. Its intersection with~$D$ lies in the relative interior. A small compact neighborhood there maps into its interior for all sufficiently large times. The volume argument forces the face to be a vertex.

Interior points of a strict improvement edge converge backward to its initial vertex. Thus membership in~$D$ propagates along that edge by the backward limit observation and closedness. On a tie edge all points are fixed, so the intersection with~$D$ is both open and closed on the edge. Following paths shows that~$D$ contains a sink and contains every vertex of each sink it meets.

Finally, induct on the dimension of a face~$J$ whose vertices belong to~$D$. Once~$\partial J\subseteq D$, any omitted point can be excluded from a compact neighborhood~$B$ of~$D\cap J$ in~$J$ with~$\varphi_T B\subseteq\Int_J B$ for some~$T>0$. Then~$C=J\setminus\Int_J B$ is a compact neighborhood in the relative interior of~$J$, and
\begin{equation*}
 \varphi_{-T}C\subseteq J\setminus B\subseteq\Int_J C\,.
\end{equation*}
The same volume argument in reverse time gives a contradiction.
\end{proof}

\section{A variable speed over a zero-entropy flow}\label{ent:change}

Let~$\varphi$ and~$\chi$ be continuous flows on compact metric spaces~$Q$ and~$Y$, with~$h(\varphi,Q)=0$ and~$h(\chi,Y)<\infty$. For continuous~$V:Q\to[0,1]$ define
\begin{equation*}
 \tau_q(t)=\int_0^t V(\varphi_s q)\,ds\,,\qquad
 \Phi_t(q,y)=(\varphi_t q,\chi_{\tau_q(t)}y)\,.
\end{equation*}
The identity~$\tau_q(s+t)=\tau_q(s)+\tau_{\varphi_s q}(t)$ makes~$\Phi$ a continuous flow. The relative variational principle of Ledrappier and Walters~\cite{LW} gives a general framework for entropy over a factor. We give a direct count that also covers orbits along which the fiber never moves.

\begin{proposition}\label{ent:formula}
For every nonempty compact invariant set~$D\subseteq Q$,
\begin{equation*}
 \begin{aligned}
 h(\Phi,D\times Y)&=h(\chi,Y)c_D\,,\\
 c_D&=\lim_{T\to\infty}\frac1T\max_{q\in D}\tau_q(T)
     =\max_{\mu\in\mathcal M_\varphi(D)}\int_D V\,d\mu\,,
 \end{aligned}
 \tag{1}\label{1}
\end{equation*}
where~$\mathcal M_\varphi(D)$ consists of probability measures on~$D$ invariant under every time map of~$\varphi$.
\end{proposition}
\begin{proof}
Put~$M(T)=\max_{q\in D}\tau_q(T)$. Additivity along orbits gives subadditivity of~$M$. Since~$0\le M(T)\le T$, dividing a long interval into blocks of any fixed length and a remainder gives~$M(T)/T\to\inf_{S>0} M(S)/S$. Integrating~$\tau_q(T)$ against an invariant probability bounds its average speed by this infimum. Conversely, take maximizing points~$q_T$. Every weak limit of the measures
\begin{equation*}
 \frac1T\int_0^T\delta_{\varphi_t q_T}\,dt
\end{equation*}
as~$T\to\infty$ attains the infimum and is invariant, since a fixed time shift changes only the ends of the interval.

For a flow~$\psi$, let~$s_\psi(T,\eps)$ be the largest cardinality of an~$\eps$-separated set and~$r_\psi(T,\eps)$ the smallest number of open~$\eps$-balls covering the space for the metric
\begin{equation*}
 d_T^\psi(x,x')=\max_{0\le t\le T}d(\psi_t x,\psi_t x')\,.
\end{equation*}
Separation means pairwise distance at least~$\eps$. We count on~$D$ and on~$D\times Y$ with the maximum product metric. Both counts give time-one entropy by taking the upper exponential growth rate as~$T\to\infty$, then letting~$\eps\downarrow0$. Indeed, uniform continuity over one time unit controls the gaps between integer samples, and~$r_\psi(T,\eps)\le s_\psi(T,\eps)\le r_\psi(T,\eps/2)$.

For the lower bound, the continuous nondecreasing clock at~$q_T$ runs through every time in~$[0,M(T)]$, which contains~$[0,c_DT]$. Hence
\begin{equation*}
 s_\Phi(T,\eps)\ge s_\chi(c_DT,\eps)\,.
\end{equation*}
If~$c_D=0$, nonnegativity suffices.

For the upper bound, given~$\eps>0$ choose~$\kappa>0$ so that every fiber point moves less than~$\eps/3$ in time~$|t|\le 2\kappa$. Fix an integer~$L\ge1$. Choose~$0<\delta<\eps/3$ so that base points at distance less than~$\delta$ have speeds differing by less than~$\kappa/(2L)$. Assign each~$q\in D$ a center~$q_0$ from a minimal cover by open~$d_T^\varphi$-balls of radius~$\delta$. Record
\begin{equation*}
 k_j(q)=\left\lfloor\frac{\tau_q(jL)-\tau_{q_0}(jL)}{\kappa}\right\rfloor
 \qquad(0\le j\le\lfloor T/L\rfloor)\,.
\end{equation*}
We have~$k_0=0$ and successive entries differ by at most one. For a fixed center there are at most~$3^{\lfloor T/L\rfloor}$ records.

Two points with the same center and record have clocks differing by less than~$\kappa$ at each recorded time~$jL$ and by less than~$2\kappa$ throughout each block, including the final partial block. If their fiber coordinates start in the same~$d^\chi_{M(T)}$-ball of radius~$\eps/4$, the fiber distance at equal clock times is less than~$\eps/2$. The clock difference adds less than~$\eps/3$. Thus
\begin{equation*}
 s_\Phi(T,\eps)\le r_\varphi(T,\delta)\,3^{\lfloor T/L\rfloor}
                   r_\chi(M(T),\eps/4)\,.
\end{equation*}
For each~$\eta>0$ and all~$S\ge0$,
\begin{equation*}
 \log r_\chi(S,\eps/4)\le C_{\eps,\eta}+S\big(h(\chi,Y)+\eta\big)
\end{equation*}
by the entropy bound for large~$S$ and monotonicity for bounded~$S$. The base contributes zero exponential growth at each fixed~$\delta$. The upper rate is therefore at most~$(\log 3)/L+c_D(h(\chi,Y)+\eta)$ even when~$M(T)$ stays bounded. Let~$L\to\infty$, then~$\eta\downarrow0$ and~$\eps\downarrow0$.
\end{proof}

We will have~$c_Q=1$ because a whole invariant face runs at speed one. On the minimal attractor the same speed function will vanish identically or stay positive along a periodic orbit.

\section{Encoding integers by correlations on one orbit}\label{und:sec}

Given an integer polynomial~$p$ in~$\ell\ge1$ variables, we construct a game and a finite list of multi-affine functions~$L_j$. Under two nondegeneracy conditions, nonnegative backward averages of all~$L_j$ force a zero of~$p$ in~$\N^\ell$. Conversely, a zero gives a periodic orbit with all averages strictly positive. The tests must use one orbit. Averaging over several orbits would allow different frequency ratios to pass different tests.

\subsection{A family of periodic orbits}

In centered coordinates~$z=2x-1$, a payoff difference~$2vw$ gives~$\dot z=v(1-z^2)w$. Pair two such players to obtain
\begin{equation*}
 \dot z=v(1-z^2)w\,,\qquad \dot w=-v(1-w^2)z\,,\qquad
 (z,w)\in[-1,1]^2\,.
 \tag{3.1}\label{3.1}
\end{equation*}
The speed~$v\ge0$ is constant along an orbit. For any observable~$F$ we use the backward average
\begin{equation*}
 \avg{F}=\lim_{S\to\infty}\frac1S\int_0^S F(\psi_{-t}\xi)\,dt
\end{equation*}
along the orbit through~$\xi$ of the system~$\psi$ under consideration.

\begin{lemma}\label{und:clock}
For~$v>0$, every interior orbit of~\eqref{3.1} other than the center is periodic. With amplitude~$r=\max |z|$, put
\begin{equation*}
 P(r)=4\int_0^{\pi/2}\frac{d\theta}{\sqrt{1-r^2\sin^2\theta}}\,,\qquad
 J(r)=4\int_0^{\pi/2}\sqrt{1-r^2\sin^2\theta}\,d\theta\,.
\end{equation*}
The period is~$P(r)/v$, and
\begin{equation*}
 \avg{1-z^2}=\frac{J(r)}{P(r)}\,,\qquad
 \frac{r^2}{2}\le\avg{z^2}\le r^2\,.
 \tag{3.2}\label{3.2}
\end{equation*}
As~$r$ increases from zero to one, $P$ increases strictly from~$2\pi$ to infinity and~$J$ decreases from~$2\pi$ to~$4$. For~$r\le1/2$ some phase~$\phi$ satisfies
\begin{equation*}
 \sup_{t\in\R}\left|z(-t)-r\sin\left(\frac{2\pi vt}{P(r)}+\phi\right)\right|
 \le4r^3\,.
 \tag{3.3}\label{3.3}
\end{equation*}
For every~$0<r<1$, a half-period shift negates~$z$. If~$v=1$ and~$z(-t)$ crosses zero upwards at~$t=0$, then~$z(-P(r)s)\to\sgn(\sin 2\pi s)$ in~$L^1[0,1]$ as~$r\uparrow1$.
\end{lemma}
\begin{proof}
The first integral~$(1-z^2)(1-w^2)=1-r^2$ gives closed interior level curves. In backward time write
\begin{equation*}
 z=r\sin\theta\,,\qquad w=\frac{-r\cos\theta}{\sqrt{1-r^2\sin^2\theta}}\,,
 \qquad \theta'=v\sqrt{1-r^2\sin^2\theta}\,.
\end{equation*}
This parametrization holds through the turning points. Integration gives the period, half-period symmetry and the identity in~\eqref{3.2}. The time density in~$\theta$ is proportional to~$(1-r^2\sin^2\theta)^{-1/2}$. It is increasing in~$\sin^2\theta$, so weighting by it raises the mean of~$\sin^2\theta$ from~$1/2$ or leaves it unchanged. The endpoint limits follow from the integrals.

Both the instantaneous and mean angular speeds lie in~$[v\sqrt{1-r^2},v]$. Starting with~$\phi=\theta(0)$, the phase error returns to zero each period and is bounded in absolute value by
\begin{equation*}
 2\pi\frac{1-\sqrt{1-r^2}}{\sqrt{1-r^2}}\le4r^2\qquad(r\le1/2)\,.
\end{equation*}
This gives~\eqref{3.3}. At the indicated zero crossing the oscillator has the sign of the limiting square wave on each half-period. The~$L^1$ error is~$\avg{1-|z|}\le\avg{1-z^2}=J(r)/P(r)\to0$.
\end{proof}

\subsection{Forcing odd period ratios}

Choose an integer~$d\ge1$ bounding the degree of~$p$. Define
\begin{equation*}
 \begin{aligned}
 Q(N_1,\ldots,N_\ell)&=2^d p\big((N_1-1)/2,\ldots,(N_\ell-1)/2\big)\,,\\
 G(a,v_1,\ldots,v_\ell)&=a^d Q(v_1/a,\ldots,v_\ell/a)\,.
 \end{aligned}
\end{equation*}
Both are integer polynomials, with~$G$ understood by expansion even at~$a=0$. The zeros of~$p$ in~$\N^\ell$ correspond to zeros of~$Q$ in positive odd integers.

Use a slow oscillator~$(z,w)$ of speed one and~$\ell+1$ fast oscillators~$(f_i,g_i)$ of speeds~$v_0=a,v_1,\ldots,v_\ell$, all as in~\eqref{3.1}. The speed of each fast oscillator is the probability of action~$1$ of a separate neutral player whose payoffs are zero. The terms slow and fast refer to the desired periods, which may also be equal. Set
\begin{equation*}
 K_0=d+2\,,\qquad h=a^{K_0}\,,\qquad
 L_G=1+\sum_\alpha |G_\alpha|\,|\alpha|\,,\qquad
 a_*=\frac1{1000(1+L_G)}\,,
\end{equation*}
where~$G_\alpha$ is a coefficient and~$|\alpha|$ the total degree of its monomial. Thus~$L_G$ bounds the Lipschitz constant on the unit cube in the maximum norm. Require the exact inequalities
\begin{equation*}
 0<a\le a_*\,,\qquad a/2\le v_i\le1/2\quad(1\le i\le\ell)\,.
 \tag{3.4}\label{3.4}
\end{equation*}
We test the averages of the following expressions, taking both signs separately.
\begin{equation*}
 \begin{aligned}
 &1-z^2-3a/5\,,\qquad 4a/5-(1-z^2)\,,\\
 &f_i^2-h^2/4\,,\qquad h^2-f_i^2\,,\qquad zf_i-ah
       &&(0\le i\le\ell)\,,\\
 &a^{d+1}\pm G(a,v_1,\ldots,v_\ell)\,.
 \end{aligned}
 \tag{3.5}\label{3.5}
\end{equation*}

\begin{lemma}\label{und:encode}
Suppose the slow oscillator is interior, \eqref{3.4} holds, and every expression in~\eqref{3.5} has average at least~$-a^{2K_0+2}$. Then~$p$ has a zero in~$\N^\ell$. Conversely, given such a zero, a periodic orbit with interior slow oscillator realizes every inequality in~\eqref{3.4} strictly and has strictly positive averages in~\eqref{3.5}.
\end{lemma}
\begin{proof}
Put~$e=a^{2K_0+2}$. Since~$a\le1/2000$ and~$K_0\ge3$, the tests give
\begin{equation*}
 0.59a\le\avg{1-z^2}\le0.81a\,,\qquad
 h^2/5\le\avg{f_i^2}\le2h^2\,,\qquad
 \avg{zf_i}\ge ah/2\,.
 \tag{3.6}\label{3.6}
\end{equation*}
This excludes the slow center and every fast center. It excludes fast boundary orbits as well, since at positive speed any such orbit tends backward to a vertex and has~$\avg{f_i^2}=1$. Denote the slow period by~$T$ and the fast amplitudes and periods by~$r_i$ and~$T_i=P(r_i)/v_i$. By~\eqref{3.2},
\begin{equation*}
 r_i\le2h\,,\qquad \frac4{0.81a}\le T\le\frac{2\pi}{0.59a}\,.
\end{equation*}

Suppose~$T/T_i$ is not an integer. The mean of~$z(-t)$ times any sinusoid of frequency~$1/T_i$ is zero. Indeed, split the corresponding complex exponential integral into slow periods. The complete periods contribute a bounded geometric sum with ratio~$\exp(2\pi\mathrm i T/T_i)\ne1$, and the remainder has length at most~$T$. For an even integer ratio the same mean vanishes because a shift by~$T/2$ negates~$z$ and preserves the sinusoid. In either case~\eqref{3.3} implies
\begin{equation*}
 \avg{zf_i}\le4r_i^3\le32h^3<ah/2\,,
\end{equation*}
contrary to~\eqref{3.6}. Thus~$n_i=T/T_i$ is a positive odd integer for every~$i$. In particular~$n_0=Ta/P(r_0)\le1/0.59<2$, so~$n_0=1$.

Now~$T=P(r_0)/a$ and~$1\le P(r_i)/(2\pi)\le(1-r_i^2)^{-1/2}$. Hence
\begin{equation*}
 |v_i-n_i a|=v_i\left|1-\frac{P(r_0)}{P(r_i)}\right|\le8h^2\,.
\end{equation*}
In particular~$n_i a\le1/2+8h^2<1$ for~$i\ge1$. Applying the Lipschitz bound to the last two tests gives
\begin{equation*}
 \begin{aligned}
 a^d|Q(n_1,\ldots,n_\ell)|&=|G(a,n_1a,\ldots,n_\ell a)|\\
 &\le a^{d+1}+e+8L_G h^2<a^d\,.
 \end{aligned}
\end{equation*}
Indeed, after division by~$a^d$ the bound is~$a+a^{d+6}+8L_Ga^{d+4}<1$ since~$L_Ga<1/1000$. Integrality gives~$Q(n)=0$, so~$((n_i-1)/2)_{i=1}^\ell$ is a zero of~$p$ in~$\N^\ell$.

Conversely, take the corresponding positive odd integers~$n_1,\ldots,n_\ell$ and let~$n_0=1$. For small~$a>0$ set~$v_i=n_i a$ and give all fast oscillators amplitude~$h$. Choose the slow amplitude~$r$ to give period~$T=P(h)/a$, possible by Lemma~\ref{und:clock}. Then~$G=0$ and every fast period divides~$T$. As~$a\downarrow0$ we have~$r\uparrow1$ and
\begin{equation*}
 \frac{\avg{1-z^2}}a=\frac{J(r)}{P(h)}\longrightarrow\frac2\pi\in(3/5,4/5)\,,
 \qquad \frac{\avg{f_i^2}}{h^2}\longrightarrow\frac12\,.
\end{equation*}
Choose simultaneous upward zero crossings in backward time. The square-wave limit and~\eqref{3.3} give
\begin{equation*}
 \frac{\avg{zf_i}}h\longrightarrow
 \int_0^1\sgn(\sin 2\pi s)\sin(2\pi n_i s)\,ds
 =\frac{2}{\pi n_i}>0\,.
\end{equation*}
There are only finitely many fixed~$n_i$. Thus for small enough~$a$ every correlation exceeds~$ah$, and all the remaining inequalities hold strictly.
\end{proof}

\subsection{Multi-affine tests}

A payoff can depend affinely on each opponent's mixed strategy. To implement a power such as~$f_i^2$ we therefore need an additional player. The extra player's initial condition is free, so the tests must also detect inaccurate copies.

For each repeated coordinate~$q$, add enough copies~$q'$ to assign each occurrence in a monomial to a different player. Copy a neutral player by another neutral player. For an oscillator coordinate, use the original player's payoff difference, driven by the original partner and the original speed. Copies never affect the original equations. Each pair~$q,q'$ solves the same scalar nonautonomous equation, so uniqueness preserves their order even at endpoints. It follows that
\begin{equation*}
 \avg{|q-q'|}=\big|\avg{q-q'}\big|\,.
 \tag{3.7}\label{3.7}
\end{equation*}

All the averages used here exist. On a nonconstant interior oscillator orbit, the inverse hyperbolic tangents of an interior centered coordinate and its interior copy differ by a constant. The copy is therefore periodic, while endpoint copies are fixed. At zero speed or at the center the copies are constant. On a positive-speed boundary orbit the original pair tends backward to a vertex. Each copy is fixed or converges to an endpoint because its driving term has a nonzero limit. Thus in backward time every coordinate is periodic, constant or convergent. Replacing convergent coordinates by their limits leaves polynomial averages unchanged. Uniform approximation of the remaining periodic functions by trigonometric polynomials gives the averages even for incommensurable periods.

Let~$\mathcal U$ consist of the expanded polynomials in~\eqref{3.5}. Put
\begin{equation*}
 C_0=1+\max_{U\in\mathcal U}\sum_\alpha |U_\alpha|\,|\alpha|\,,\qquad
 j_0=2K_0+2\,,\qquad b_0=C_0^{-1}\prod_{j=1}^{j_0}t_j\,,
\end{equation*}
where~$t_j$ are the probabilities of~$j_0$ new neutral players. Form a list~$L_1,\ldots,L_N$ of rational multi-affine functions as follows.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
 \item Include~$a$, $a_*-a$, $v_i-a/2$ and~$1/2-v_i$ for~$1\le i\le\ell$, listing the first two only once. We handle~$a=0$ separately below.
 \item Include~$a/2-t_j$ for each~$j$ and both~$b_0\pm(q-q')$ for each copy.
 \item Include~$\widetilde U$ for each~$U\in\mathcal U$, replacing repeated factors in each monomial by their copies.
 \item Include~$1/2+z$ and~$1/2-z$ to detect the slow boundary.
\end{enumerate}

If~$a>0$, the slow oscillator is interior and all~$\avg{L_j}\ge0$, then~\eqref{3.4} holds. By~\eqref{3.7} each copy has mean absolute error at most~$b_0$. Telescoping each product one factor at a time, using that every factor has absolute value at most one, gives
\begin{equation*}
 |\avg{U-\widetilde U}|\le C_0 b_0\le(a/2)^{j_0}\le a^{2K_0+2}\,.
\end{equation*}
Lemma~\ref{und:encode} now gives a zero of~$p$ in~$\N^\ell$. Conversely, given a zero, use the periodic orbit in that lemma, initialize each copy at its original value and put~$t_j=a/4$. Then all~$\avg{L_j}>0$, the last two because~$\avg z=0$.

The preference graph of the players so far is strongly connected. Neutral players can switch freely. Set all fast speeds to zero to adjust the fast pairs and their copies by ties. The slow pair forms a directed four-cycle on its pure profiles. Along this cycle each slow copy can be set when its original partner has the required sign. Continue around the cycle to the desired original profile, then set all neutral players to their targets.

\section{Competition and the minimal attractor}\label{und:geom}

We now add players who compete for action~$1$. If each assigns it positive probability, a failed average test drives all these probabilities to one in backward time. On the periodic orbit passing all tests strictly, we can balance the competition.

\subsection{One sink and one minimal attractor}

Add a neutral player with probability~$\lambda_j$ for each~$L_j$. Assign two indices to every test, making~$m=2N$ indices in total, and denote the test at index~$i$ by~$j(i)$. A further group of~$k=\lceil\log_2 m\rceil$ neutral players determines weights~$s_1,\ldots,s_m$. Fix a surjection from~$\{0,1\}^k$ onto~$\{1,\ldots,m\}$ and let~$s_i$ be the probability of outcome~$i$ under independent mixing. These weights are multi-affine, constant along orbits, nonnegative and sum to one. Every choice~$s_i=1$ is available. This realizes all the weights we need with two actions per player.

Call all players introduced so far the \emph{base}. Their graph remains strongly connected. Choose rational~$c_j>0$ so that~$|c_jL_j|\le1/(8m)$ on the whole base, for example
\begin{equation*}
 c_j=\frac{1}{8m(1+\sum_\alpha |(L_j)_\alpha|)}\,.
\end{equation*}
Give both indices of~$1/2-z$ the sign~$\sigma_i=-1$ and all others~$\sigma_i=1$. Define
\begin{equation*}
 D=m-\tfrac32\,,\qquad b_i=c_{j(i)}\lambda_{j(i)}L_{j(i)}+\sigma_i D z s_i\,.
\end{equation*}
Add~$m$ competitors with probabilities~$x_i$ governed by
\begin{equation*}
 \dot x_i=x_i(1-x_i)\left(b_i-\sum_{k\ne i}x_k\right)\,,\qquad
 V=\prod_{i=1}^m x_i\,.
 \tag{4.1}\label{4.1}
\end{equation*}
Each expression in parentheses is multi-affine in the opponents' probabilities. Evaluating it at pure profiles and giving action~$0$ payoff zero specifies a rational payoff table. Write~$Q$ for the state space of this intermediate game and~$\varphi$ for its flow. The polynomial~$Q$ from Section~\ref{und:sec} will no longer be needed.

\begin{lemma}\label{und:geometry}
The unique sink~$H$ consists of all pure profiles except those with every competitor playing~$1$. Its content is~$\cont(H)=\{V=0\}$, and it has no local source. The unique minimal attractor is
\begin{equation*}
 \A=\bigcap_{t\ge0}\varphi_t N_\rho\,,\qquad N_\rho=\{V\le\rho\}\,,\qquad
 \frac{D+1/(8m)}{m-1}<\rho<1\,.
 \tag{4.2}\label{4.2}
\end{equation*}
\end{lemma}
\begin{proof}
If at most~$m-2$ other competitors play~$1$, choosing~$s_i=1$ and~$z=\sigma_i$ makes entry into action~$1$ strictly profitable. Choosing~$z=-\sigma_i$ instead favors exit. When all other competitors play~$1$, entry is strictly unprofitable at every base profile. The base can move between any two pure profiles without changing the competitors. Thus one can pass through the all-zero profile of the competitors to connect any two profiles in~$H$. Every excluded profile has an exit to~$H$, which has no outgoing arc. The probability of an excluded profile under independent mixing, summed over the base, is~$V$.

\emph{Excluding local sources.}
A face extending beyond the content must allow every competitor to play~$1$. At a local source some~$x_i=0$. Each competitor with~$x_i<1$ must have nonnegative payoff difference, strictly positive if~$x_i=0$. Let~$r$ count the competitors playing~$1$ with certainty. If~$1\le r<m$, among the others choose~$i$ with~$s_i\le1/(m-r)$. Then
\begin{equation*}
 b_i\le \frac1{8m}+\frac{D}{m-r}<r\,,
 \tag{4.3}\label{4.3}
\end{equation*}
since~$r(m-r)\ge m-1$. The competition term is at least~$r$, a contradiction.

Suppose~$r=0$. Two indices with~$b_i\le0$ give a contradiction. If either coordinate vanishes, strict positivity fails, and if both are positive, each makes the other's payoff difference negative. The base must be stationary by indifference on each support. Hence the slow pair is at a vertex or at its center. At~$z=1$ take the two indices of~$1/2-z$, and at~$z=-1$ those of~$1/2+z$. In both cases the two terms in each~$b_i$ are nonpositive.

At the center, $z=0$. If any~$\lambda_j=0$ or any~$L_j\le0$, the same two-index argument applies. Otherwise every~$L_j>0$, in particular~$a>0$. At a stationary point the averages are the values themselves. The copy estimate of Section~\ref{und:sec} therefore gives~\eqref{3.6}, impossible at the center.

\emph{Trapping.}
When~$\rho\le V<1$, every~$x_k\ge\rho$, so all payoff differences in~\eqref{4.1} are at most~$D+1/(8m)-(m-1)\rho<0$. Hence~$\dot V<0$. The flow takes~$N_\rho$ into its interior for positive time. Its nested compact images converge uniformly in distance to their intersection~$\A$, which is invariant and contains~$\cont(H)$. No point of~$\A$ with~$V>0$ can have~$m-1$ competitor coordinates equal to one. The remaining positive coordinate would tend backward to one by the same strict payoff bound, contradicting~\eqref{4.2}.

\emph{Minimality.}
Fix~$q\in\A$ with~$V(q)>0$. Leave its base and its coordinates equal to one unchanged. Subtract~$\delta>0$ from each finite log ratio~$X_i=\log(x_i/(1-x_i))$ to obtain~$q_\delta$. Use a subscript~$\delta$ for the perturbed solution and primes for backward time. Then
\begin{equation*}
 (X_i-X_{i,\delta})'=\sum_{k\ne i}(x_k-x_{k,\delta})\,.
\end{equation*}
As long as all finite differences are positive, they are nondecreasing. Thus each remains at least~$\delta$ for all backward time.

If~$V$ along the perturbed orbit fails to tend backward to zero, there are times~$t_n\to\infty$ with all~$x_{k,\delta}\ge\eps>0$. Pass to a subsequence so that~$\varphi_{-t_n}q$ converges in~$\A$. In the limit all competitor probabilities are at least~$\eps$, so two fixed indices~$i,j$ have original probabilities at most~$1-\kappa$ along this subsequence for some~$\kappa>0$. At those times both log-ratio differences are bounded, while both probability differences are at least~$\delta\eps\kappa$ by the derivative of the logistic function. Bounded velocities preserve half this lower bound on infinitely many disjoint intervals of a common positive length. Integrating the displayed equation forces both log-ratio differences to diverge, a contradiction.

Thus~$q_\delta$ approaches~$\cont(H)$ backward. Every attracting set contains~$\cont(H)$ by Lemma~\ref{pre:face}, so it contains~$q_\delta$ by the backward limit observation. Letting~$\delta\downarrow0$ gives~$q$ as well. This proves minimality and uniqueness.
\end{proof}

\subsection{When does the attractor extend beyond the content?}

\begin{lemma}\label{ent:bounded}
If~$p$ has no zero in~$\N^\ell$, then~$\A=\cont(H)$. If it has a zero there, some forward orbit over a periodic base starts in~$\{0<V<\rho\}$ and keeps all competitors' probabilities uniformly away from zero and one.
\end{lemma}
\begin{proof}
Suppose first that there is no zero. From any point with~$V>0$ we show that all~$x_i$ tend to one in backward time. Coordinates already equal to one stay there. The finite log ratios satisfy
\begin{equation*}
 X_i'=-b_i+\sum_{k\ne i}x_k\,.
 \tag{4.4}\label{4.4}
\end{equation*}

On the slow boundary we have~$z\to1$ or~$z\to-1$. Take the two indices of~$1/2-z$ in the first case and of~$1/2+z$ in the second. Eventually both~$b_i\le0$. Both probabilities then have positive lower bounds and force one another toward one by~\eqref{4.4}. If~$r$ competitors tend to one and~$r<m$, choose a remaining index with~$s_i\le1/(m-r)$. The weights are constant along the orbit, so~\eqref{4.3} gives an eventual strictly positive lower bound on~$X_i'$. Induction proves the claim.

In the slow interior, $z$ is zero or periodic with mean zero, hence has a bounded primitive. As soon as one~$x_i$ tends to one, integration of~\eqref{4.4} for each remaining index gives the same conclusion, since~$|c_j\lambda_jL_j|\le1/(8m)$ and~$\sigma_i D s_i$ is constant. If any~$\lambda_j=0$, take both indices of that test. If~$a=0$, take both indices of~$L_j=a$. In either case the corresponding~$b_i$ have bounded primitives. A first integration of~\eqref{4.4} bounds both probabilities away from zero. A second, using their mutual contributions, drives both to one. This is why the construction uses each test twice.

It remains to consider~$a>0$ with all~$\lambda_j>0$. At least one~$\avg{L_j}$ is strictly negative, since otherwise Section~\ref{und:sec} would give a zero in~$\N^\ell$. The corresponding~$\avg{b_i}<0$ forces~$X_i\to+\infty$ if it is finite initially. In every case~$V$ tends backward to one, so no point with~$V>0$ belongs to~\eqref{4.2}.

Conversely, given a zero, use the periodic orbit with all~$\avg{L_j}>0$ and choose
\begin{equation*}
 0<\beta<\min_j c_j\avg{L_j}\,,\qquad
 \lambda_j=\frac{\beta}{c_j\avg{L_j}}\,.
\end{equation*}
Fix any available weights, for example a pure choice. Since~$\avg z=0$, the functions~$b_i$ have a common period and mean~$\beta$. The chosen probabilities are initial conditions and need not be rational.

Return to forward time. Write~$b_i(t)$ for the functions along this base orbit and choose~$M$ with
\begin{equation*}
 |F_i(t)|\le M\,,\qquad F_i(t)=\int_0^t(b_i(s)-\beta)\,ds
\end{equation*}
for every~$i$ and~$t$, possible by periodicity. Fix~$0<\eps<\rho$. For each~$T>0$ we first choose initial probabilities summing to~$\eps$ so that all competitors have equal probabilities at time~$T$.

Indeed, put~$x_i(0)=\eps\alpha_i$ for~$\alpha$ in the closed probability simplex and define
\begin{equation*}
 B_i(\alpha)=\int_0^T (1-x_i(t))\left(b_i(t)-\sum_{k\ne i}x_k(t)\right)dt\,.
\end{equation*}
These functions are continuous and~$x_i(T)=\eps\alpha_i\exp(B_i(\alpha))$, including when~$\alpha_i=0$. By Brouwer's fixed point theorem the map
\begin{equation*}
 \alpha\longmapsto
 \left(\frac{\exp(-B_i(\alpha))}{\sum_j\exp(-B_j(\alpha))}\right)_i
\end{equation*}
has a fixed point. It is interior and gives the desired equality.

For any pair,
\begin{equation*}
 \frac{d}{dt}\big(X_i-X_j-F_i+F_j\big)=x_i-x_j\,.
\end{equation*}
Once the expression in parentheses exceeds~$2M$, we have~$X_i>X_j$, so the expression increases and equality at~$T$ is impossible. Interchanging~$i,j$ shows that~$|X_i-X_j|\le4M$ throughout~$[0,T]$. Take a convergent subsequence of initial conditions as~$T\to\infty$. At least one initial probability is at least~$\eps/m$, and all are at most~$\eps<1$. The log-ratio bound keeps the limit interior. Continuous dependence gives the same bound for all forward times.

Set~$Y_i=X_i-F_i$. Then~$\dot Y_i=\beta-\sum_{j\ne i}x_j$. If~$Y_i$ is below a sufficiently negative fixed threshold, all~$X_j\le Y_i+5M$, so~$\dot Y_i\ge\beta/2$. This gives a uniform lower bound on the log ratios. Initially~$0<V<\rho$, so~$V\le\rho$ thereafter. At each time some~$x_j\le\rho^{1/m}$, which together with the difference bound gives a uniform upper bound. The forward limit set lies in~$\A$ by~\eqref{4.2}.
\end{proof}

\section{Periodicity and zero entropy}\label{ent:zerosec}

We compare two solutions of the competition equations over the same base orbit. Fix the set~$I$ of indices with~$0<x_i<1$ and fix the endpoint values of all other coordinates. For two solutions with these data and the same base, put~$d=X-\widetilde X$ and~$e=x_I-\widetilde x_I$ on the finite coordinates. When~$|I|\ge2$, the matrix~$W=\mathrm{Id}-\mathbf1\mathbf1^{\mathsf T}$ is invertible, with eigenvalues~$1$ and~$1-|I|$. In forward time,
\begin{equation*}
 \dot d=We\,,\qquad
 \frac{d}{dt}\left(\tfrac12 d^{\mathsf T}W^{-1}d\right)
 =d^{\mathsf T}e>0\qquad(d\ne0)\,.
 \tag{5.1}\label{5.1}
\end{equation*}
The strict sign follows from monotonicity of the logistic function. The quadratic form itself is indefinite.

\begin{lemma}\label{ent:period}
If~$p$ has a zero in~$\N^\ell$, then~$\A\setminus\cont(H)$ contains a nonstationary periodic orbit.
\end{lemma}
\begin{proof}
The forward limit set from Lemma~\ref{ent:bounded} is nonempty, compact and invariant. All its competitor probabilities stay away from the endpoints. Choose a complete orbit in this set and let~$T>0$ be a period of its base, which lies on the chosen periodic base orbit.

Compare the orbit with its translate by~$T$. The quadratic form in~\eqref{5.1} is bounded and nondecreasing on the entire real line. On the bounded range of the log ratios the logistic derivative has a positive minimum~$c$, so the derivative of the form is at least~$c\|d\|_2^2$. Its integral over~$\R$ is finite. Thus there are sequences of times tending to each end of the line along which~$d\to0$. Both limiting values of the form are zero. It is constant, and~\eqref{5.1} gives~$d\equiv0$. The orbit is~$T$-periodic and its slow oscillator is nonstationary.
\end{proof}

\begin{lemma}\label{ent:zero}
The intermediate flow has~$h(\varphi,Q)=0$ for every~$p$.
\end{lemma}
\begin{proof}
By the variational principle and ergodic decomposition for the time-one map~\cite[Chapter~8]{Walters}, it suffices to show that each of its ergodic invariant probabilities~$\mu$ has zero entropy.

\emph{The base.}
All neutral probabilities, speeds and oscillator first integrals are constant almost surely by ergodicity. The type of each oscillator orbit is also fixed almost surely. At zero speed every coordinate of the pair and its copies is fixed by the map, hence constant almost surely. At positive speed recurrence excludes nonstationary boundary orbits. Each original pair is therefore fixed or moves on a single closed curve by translation of its phase.

An interior copy of an interior centered coordinate differs from it by a constant in inverse hyperbolic tangent coordinates, and that constant is fixed almost surely. Endpoint copies and copies with zero driving term are stationary. At an original vertex an interior copy with nonzero drive would be strictly monotone and could not recur. It follows that the base state is recovered almost surely from the phases of the nonstationary pairs and fixed constants. The joint phase distribution is invariant under a translation on a finite-dimensional torus. The phases need not be independent. Translation is an isometry and has zero topological entropy, so its factor on the base has zero measure entropy.

\emph{The competitors.}
The set~$I$ and all endpoint choices are invariant and hence fixed almost surely. Disintegrate~$\mu$ over its base projection~$\nu$, writing~$\mu_\xi$ for the conditional law at~$\xi$. If~$S$ denotes the time-one map on the base and~$T_\xi$ the corresponding map of the competitor variables, then
\begin{equation*}
 (T_\xi)_*\mu_\xi=\mu_{S\xi}\qquad\text{for }\nu\text{-almost every }\xi
\end{equation*}
by invariance, invertibility of~$S$ and uniqueness of disintegration. Consequently, drawing two independent samples from~$\mu_\xi$ at a common~$\xi$ gives an invariant probability for the simultaneous time-one map.

For~$|I|\ge2$, a pair of distinct samples cannot recur. Indeed, the continuous quadratic form in~\eqref{5.1} on this relative interior strictly increases over the first step and never decreases thereafter. By recurrence the paired measure is concentrated on the diagonal. Thus~$\mu_\xi$ is a point mass almost surely.

If~$|I|=1$, the single finite log ratio changes in one step by a translation depending only on the base, since all other competitors are fixed at endpoints. For its conditional distribution function~$F_\xi$ take the lower median~$m(\xi)=\inf\{u:F_\xi(u)\ge1/2\}$. It commutes with translations and is measurable since the same infimum can be taken over rationals. Subtracting~$m(\xi)$ from the log ratio gives an invariant random variable, constant almost surely by ergodicity. The conditional laws are again point masses. If~$I$ is empty this is immediate.

Projection to the base is therefore an isomorphism modulo null sets, with inverse given by the measurable graph of the conditional atoms. Thus~$\mu$ has zero entropy.
\end{proof}

\section{A fixed game with positive entropy}\label{ent:positiveSec}

We need a single rational two-action game with positive entropy. We construct one by alternating a rotation and a shear. The resulting return map crosses two disjoint strips with enough room to replace the driving field by a rational polynomial.

\begin{lemma}\label{ent:positive}
There is a fixed rational game with two actions per player whose replicator flow~$\chi$ on its state space~$Y_0$ satisfies~$h(\chi,Y_0)>0$.
\end{lemma}
\begin{proof}
Consider the map
\begin{equation*}
 \mathcal P(x,y)=(5-10x^2-y,x)
\end{equation*}
and the strips~$S_\pm=I_\pm\times[-1,1]$, where~$I_-=[-0.9,-0.4]$ and~$I_+=[0.4,0.9]$. On the inner vertical edge of each strip the first image coordinate is at least~$2.4$, and on the outer edge it is at most~$-2.1$. The second coordinate has absolute value at most~$0.9$ on both strips.

A crossing is a path in a strip joining its vertical edges. Any continuous map within~$1/20$ of~$\mathcal P$ on the two strips in maximum norm takes each crossing to a path containing a crossing of each strip. For either target, stop at the first visit to its far edge and start at the last preceding visit to its near edge. The intervening subpath remains in the strip. Beginning with a crossing of the first prescribed strip and successively restricting the initial path to subpaths realizes every word of length~$n$ in the two strips. Distinct words give points separated by at least~$0.8$ in the first coordinate at some iterate before~$n$.

\emph{The return map.}
The map~$\mathcal P$ is the quarter-turn~$(x,y)\mapsto(-y,x)$ followed by the shear~$(u,v)\mapsto(u+5-10v^2,v)$. Use~\eqref{3.1} with speed one, starting at~$(z,w)=(0,1/2)$ in forward time. Its period is~$T_*=P(1/2)$ in the notation of Lemma~\ref{und:clock}. The coordinate~$z$ is positive on the first half-period and negative on the second. Write~$[u]_+=\max(u,0)$. Substitution of~$\cos\theta$ gives
\begin{equation*}
 I=\int_0^{T_*}[z(t)]_+\,dt
 =\int_0^\pi\frac{(\sin\theta)/2}{\sqrt{1-(\sin^2\theta)/4}}\,d\theta
 =\log 3=\int_0^{T_*}[-z(t)]_+\,dt\,.
\end{equation*}
Thus the planar field
\begin{equation*}
 F(x,y,z)=\frac{\pi}{2I}[z]_+(-y,x)+\frac1I[-z]_+(5-10y^2,0)
\end{equation*}
implements the two operations in one period. Paths starting in the strips stay in~$[-24,24]^2$ throughout. The rotation preserves a radius less than~$1.4$, and during the shear the second coordinate stays fixed while the first moves monotonically between its endpoint values.

\emph{Rational approximation.}
Put~$\xi=(x,y)$ and~$q_i=1/2+\xi_i/128$. On~$[1/4,3/4]^2\times[-1,1]$ choose rational polynomials~$P_i(q_1,q_2,z)$ within~$\delta$ of
\begin{equation*}
 \frac{F_i(\xi,z)}{128q_i(1-q_i)}\,.
\end{equation*}
The equations~$\dot q_i=q_i(1-q_i)P_i$ then have velocity error at most~$32\delta$ in the original coordinates. On~$[-32,32]^2$ the field~$F$ has Lipschitz constant at most~$K=1000$ in~$\xi$ for the maximum norm, uniformly in~$z$. As~$T_*\le4\pi/\sqrt3<8$, choose a rational~$\delta>0$ with
\begin{equation*}
 256\delta e^{8K}<1/20\,.
\end{equation*}
For example, $\delta=2^{-16020}$ suffices since~$e<4$. Up to the first exit from the larger square, Gronwall's inequality bounds the trajectory error over one period by the left side. The exact path stays in the smaller square, so no exit occurs and the return error is less than~$1/20$.

The approximation is effective. With~$u=(1+z)/2$ and~$B$ a binomial random variable with parameters~$n,u$, use the Bernstein polynomial~$\mathbb E\big([\pm(2B/n-1)]_+\big)$. It has rational coefficients. Since the positive part is Lipschitz with constant one, the error at~$z$ is bounded by
\begin{equation*}
 2\mathbb E|B/n-u|\le2\sqrt{u(1-u)/n}\le 1/\sqrt n\,.
\end{equation*} For each reciprocal truncate the series
\begin{equation*}
 \frac1{q_i(1-q_i)}=4\sum_{j\ge0}(2q_i-1)^{2j}\,,
\end{equation*}
whose ratio is at most~$1/4$ on the chosen box. Rational enclosures of~$\pi$ and~$\log 3$ with these error bounds determine finite approximants to any prescribed accuracy.

\emph{Realization by players.}
Represent each~$q_i$ by a group of at least~$1+\max_j\deg_{q_i} P_j$ players. For a player in group~$i$, implement each monomial of~$P_i$ by taking its factors from distinct players, always omitting the player whose payoff is being specified. For powers of~$z$, use copies driven by the original~$w$ as in Section~\ref{und:sec}. On the diagonal where each group agrees and the copies equal~$z$, the velocities agree within each group. The diagonal is invariant and the induced equations are exactly the polynomial approximation. All payoff differences are rational and multi-affine in the opponents' probabilities.

Starting on this diagonal at the stated oscillator phase, the time-$T_*$ map satisfies the crossing condition. The~$2^n$ orbit segments obtained above separate at times~$jT_*$, $0\le j<n$, by at least~$0.8/128$ in a probability coordinate. The continuous-time count of Section~\ref{ent:change} gives~$h(\chi,Y_0)\ge(\log2)/T_*>0$. This game is fixed independently of~$p$.
\end{proof}

\section{Entropy on the minimal attractor}\label{ent:assembly}

\subsection{Running the additional flow outside the content}

\begin{proposition}\label{ent:skew}
From~$p$ one can effectively construct a rational two-action game with fixed positive full entropy and a unique minimal attractor. The entropy on this attractor is positive exactly when~$p$ has a zero in~$\N^\ell$. Each of the orbit conditions in Theorem~\ref{ent:main} is equivalent to the same condition on~$p$.
\end{proposition}
\begin{proof}
Adjoin the game of Lemma~\ref{ent:positive} to the intermediate game and multiply each new payoff difference by~$V$. Add one more player with probability~$u$ and payoff difference~$V$. The original players are unaffected. Multiplication preserves multi-affinity because the factors involve disjoint groups of players.

Let~$Y=Y_0\times[0,1]$ and let~$\widetilde\chi$ be the product of~$\chi$ with the flow of~$du/d\tau=u(1-u)$. The new flow is
\begin{equation*}
 \Phi_t(q,y,u)=\big(\varphi_t q,\widetilde\chi_{\tau_q(t)}(y,u)\big)\,,\qquad
 \tau_q(t)=\int_0^t V(\varphi_s q)\,ds\,.
\end{equation*}
All added players are indifferent over every pure profile of~$H$. Every original pure profile can reach~$H$ independently of the added players. Thus the unique sink~$H_*$ is~$H$ times all added pure profiles, and~$\cont(H_*)=\cont(H)\times Y$. A local source would project to one for~$H$, since the original players' payoffs are unchanged and a face leaving the new content projects to a face leaving~$\cont(H)$. Lemma~\ref{und:geometry} excludes this.

The unique minimal attractor is~$\A\times Y$. Uniform attraction follows from that of~$\A$. In the proof of Lemma~\ref{und:geometry} we approximated each point of~$\A$ by points approaching~$\cont(H)$ backward. Every lift of each such point approaches~$\cont(H_*)$ backward. By Lemma~\ref{pre:face} and the backward limit observation, every attracting set contains all these lifts and hence~$\A\times Y$.

The logistic flow has zero entropy. Order an~$(n,\eps)$-separated set for its time-one map by initial value. Each adjacent pair must be separated by at least~$\eps$ at some step, while at each step all adjacent gaps sum to at most one by monotonicity. This bounds the size by~$1+n/\eps$. Taking products of spanning sets for the upper bound and projecting onto~$Y_0$ for the lower bound gives
\begin{equation*}
 h(\widetilde\chi,Y)=h(\chi,Y_0)=:h_*>0\,.
\end{equation*}
The polynomial vector field on a compact cube is Lipschitz, hence so is the time-one map. For a map with Lipschitz bound~$L\ge1$ on a finite-dimensional cube, a mesh of width~$\eps/(2L^n)$ spans~$n$ steps at scale~$\eps$. Thus~$h_*<\infty$.

By Lemma~\ref{ent:zero} the intermediate flow has zero entropy. The face~$\{V=1\}$ is nonempty and invariant, so~$c_Q=1$. Applying~\eqref{1} to~$Q$ and~$\A$ gives
\begin{equation*}
 h(\Phi,Q\times Y)=h_*\,,\qquad
 \frac{h(\Phi,\A\times Y)}{h_*}
 =\max_{\mu\in\mathcal M_\varphi(\A)}\int V\,d\mu\,.
 \tag{7.1}\label{7.1}
\end{equation*}
If~$p$ has no zero in~$\N^\ell$, then~$\A=\cont(H)$ by Lemma~\ref{ent:bounded}. The speed vanishes there and the new attractor equals the new content.

Otherwise Lemma~\ref{ent:period} supplies a periodic orbit~$\Gamma\subset\A\setminus\cont(H)$. Its normalized time measure gives positive average speed because~$V$ has a positive minimum on~$\Gamma$. Fix any pure profile~$y_0$ of the positive-entropy game. It is stationary, so~$\Gamma\times\{y_0\}\times\{0\}$ and~$\Gamma\times\{y_0\}\times\{1\}$ are distinct nonstationary periodic orbits. For~$q\in\Gamma$ and a period~$T$, the clock satisfies
\begin{equation*}
 \tau_q(t+nT)=\tau_q(t)+n\tau_q(T)\,,\qquad \tau_q(T)>0\,.
\end{equation*}
For~$0<u<1$ the orbit through~$(q,y_0,u)$ approaches the first cycle backward and the second forward. Taking all phases~$t$ modulo~$T$ gives both full cycles as limit sets. The connection lies outside~$\cont(H_*)$.
\end{proof}

\subsection{Fixing the player count and the preference graph}

\begin{proof}[Proof of Theorem~\ref{ent:main}]
Write~$\langle e,k\rangle$ for the Cantor pairing function and let
\begin{equation*}
 E=\{\langle e,k\rangle:\text{machine }e\text{ halts on empty input},\ k\in\N\}\,.
\end{equation*}
The set~$E$ is~$\sig$-complete. The theorem of Davis, Putnam, Robinson and Matiyasevich~\cite{DPRM} gives a fixed integer polynomial~$p(B,X_1,\ldots,X_\ell)$ with
\begin{equation*}
 B\in E\quad\Longleftrightarrow\quad
 \exists X\in\N^\ell\quad p(B,X)=0\,.
\end{equation*}
In the formulation with integer witnesses, replace each witness by the difference of two nonnegative integers.

Apply Proposition~\ref{ent:skew} after substituting~$B$ in the coefficients. Use one symbolic expansion throughout, with a fixed degree bound in~$X$ and fixed positions for all copies and tests. Even when a coefficient vanishes, retain the corresponding copies and their comparison tests. The positive-entropy game and the final logistic player are fixed once and for all. This makes the number of players independent of~$B$.

The coefficients of~$G$ in Section~\ref{und:sec} are polynomials in~$B$. The constants~$L_G,a_*,C_0,c_j$ use only rational operations, absolute values and finite maxima. Each expression is effectively a pole-free rational function on some final half-line. Indeed, a nonzero rational function has constant sign beyond all real roots of its numerator and denominator. Compare two functions by applying the same test to their difference, treating the zero polynomial separately. Rational bounds on the moduli of polynomial roots suffice at each stage.

The same argument applies to every pure payoff difference. Since there are only finitely many, choose a common integer~$B_0\ge0$ strictly larger than all the required root bounds. For~$B\ge B_0$ each pure comparison has constant sign, allowing identically zero differences. Set~$B=B_0+b$ and call the resulting game~$G_b$. Each payoff now has one rational expression valid for all~$b\in\N$, and all games have the same preference graph.

By Proposition~\ref{ent:skew} the three properties hold on exactly~$\{b:B_0+b\in E\}$. This is a computably enumerable set, and
\begin{equation*}
 e\longmapsto\langle e,B_0+1\rangle-B_0
\end{equation*}
reduces the empty-input halting problem to it. The reduction outputs only payoffs. It never needs the real initial conditions used to prove existence of periodic orbits.
\end{proof}

\begin{corollary}\label{ent:local}
There is a rational payoff table~$G_\infty$ such that deciding positive entropy on the unique minimal attractor remains impossible in every open neighborhood of~$G_\infty$, even restricted to the family above. The family lies on a rationally parametrized curve analytic at parameter zero, evaluated at rational parameters tending to zero.
\end{corollary}
\begin{proof}
Take all action-zero payoffs to be zero. The oscillator payoff differences and those of their copies are bounded in absolute value by two. The competition differences are bounded by~$1/(8m)+D+m-1$, and the added differences by the fixed game and the bound~$V\le1$. Thus every payoff is a bounded rational function on the nonnegative integers. Under~$t=1/(b+1)$ it has at most a removable singularity at~$t=0$ and a rational limit there. These limits form~$G_\infty$. Every neighborhood contains a tail of the sequence, and increasing the second pairing coordinate in the reduction avoids any finite prefix. We need no assumption about the graph or the attractors of the limiting game.
\end{proof}

\subsection{Upper approximation and the absence of a positive lower bound}

\begin{proof}[Proof of Theorem~\ref{ent:gap}]
Fix~$b$ and choose a rational~$\rho$ as in~\eqref{4.2}. For~$n\ge1$ set
\begin{equation*}
 A_n=\max_{q\in N_\rho}\frac1n\int_0^n V(\varphi_t q)\,dt\,.
\end{equation*}
Forward invariance of~$N_\rho$ makes~$nA_n$ subadditive, so~$A_n$ converges to its infimum. This limit is~$R_b$. Indeed, every invariant probability on~$\A$ gives an average at most~$A_n$ by~$\A\subseteq N_\rho$. Conversely, a weak limit of empirical measures of maximizing orbit segments is flow invariant and supported on~$N_\rho$. Its support is therefore contained in every~$\varphi_t N_\rho$ for~$t\ge0$, hence in~$\A$. Now use~\eqref{7.1}.

We give rational error bounds for computing~$A_n$. Adjoin a coordinate~$J$ with~$\dot J=V$ and~$J(0)=0$. The polynomial coefficients give positive rational bounds~$M,L$ on the speed and Lipschitz constant of the augmented vector field in the maximum norm on~$Q\times\R$, since it is independent of~$J$. After each Euler step of size~$\Delta=n/N$, project only the original coordinates back to the cube, retaining~$J_{k+1}=J_k+\Delta V(q_k)$. Projection is nonexpanding and fixes the exact state. The local error is at most~$LM\Delta^2/2$, by integration of the speed bound. Each step amplifies errors by at most~$1+L\Delta$. Thus a bound on amplification and a bound on accumulated error are respectively
\begin{equation*}
 P_N=(1+L\Delta)^N\,,\qquad E_N=\tfrac12 M\Delta(P_N-1)\,.
\end{equation*}

Take a rational mesh of width~$1/H$ on the cube and maximize the computed final~$J$ over mesh points in~$N_\rho$, obtaining~$B_{N,H}$. Rounding each initial coordinate down to the mesh preserves~$N_\rho$, since~$V$ is a product of probabilities. The error bounds give
\begin{equation*}
 \frac{B_{N,H}-E_N}{n}\le A_n\le
 \frac{B_{N,H}+E_N+P_N/H}{n}\,.
\end{equation*}
For fixed~$n$, $P_N\le e^{Ln}$ and~$E_N\to0$. Search pairs~$(N,H)$ by increasing sum until~$2E_N+P_N/H\le n2^{-n}$. Taking the running minimum of these rational upper endpoints through~$n$ produces~$U_{b,n}\downarrow R_b$. In particular this computation never requires the value of~$h_*$.

Suppose a total computable~$f>0$ had only finitely many exceptions to~$R_b\ge f(b)$ among the positive instances. Hard-code those exceptions as positive answers. For all other inputs, search in parallel for a zero of the specialized polynomial in~$\N^\ell$ and for an~$n$ with~$U_{b,n}<f(b)$. On positive instances only the first search succeeds, and on zero instances only the second succeeds. This contradicts Theorem~\ref{ent:main}. The argument needs no uniform way to find the finite exceptional list.

Finally, multiply all payoffs of a given game by the same positive integer clearing its denominators. This rescales time uniformly, preserving the graph, the attracting sets and the orbit conditions. Both entropies are multiplied by that integer, so their ratio is unchanged.
\end{proof}

\section{Scope of the results}

The face~$\{V=1\}$ carries the full entropy and is disjoint from the minimal attractor. On the attractor a positive average speed requires a zero of the encoded polynomial in~$\N^\ell$. The orbit tests concern only the part of the attractor outside the content of the sink.

The~$\sig$ classification applies to the parameters of this family. For general rational games the reduction gives hardness without a matching upper bound. Nor does the absence of a computable positive lower bound imply that the ratio is noncomputable as a real number. Even uniformly computable reals can have undecidable positivity. The construction uses ties and neutral players. It gives no classification for strict preferences or for two-player games.

\end{document}